\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={A C4-free unicyclic graph whose energy increases after cycle-edge deletion},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}
\title{A $C_4$-free unicyclic graph whose energy increases after cycle-edge deletion}
\author{Daniel Cahill\\Independent researcher\\
\href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389}\quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Akbari, Das, Ghahremani, Koorepazan-Moftakhar and Raoufi conjectured
that deleting an edge from each cycle in a connected $C_4$-free graph
with vertex-disjoint cycles cannot increase its adjacency energy.
We give a counterexample on 50 vertices with a unique cycle of
length eight. Its adjacency spectrum reduces, through an explicit
integer change of basis, to common quadratic factors and two sextic
polynomials. Exact rational sign-isolation brackets show that deleting
the specified cycle edge strictly increases the energy.
\end{abstract}

\section{The conjecture and counterexample}
For a finite simple undirected graph $H$, let
$\mathcal E(H)=\sum_i|\lambda_i(A_H)|$ be its adjacency energy,
with eigenvalues counted with algebraic multiplicity. The behavior of
this quantity under edge deletion has been studied extensively;
see, for example, Day and So~\cite{ds} and Wang and So~\cite{ws}.
The latter proved that the cycle $C_n$ itself has greater energy than
$P_n$ for $n\ne4$.

Akbari et al.~\cite[Conjecture~5, p.~546]{akbari} proposed that if
$H$ is a connected $C_4$-free graph whose cycles are pairwise vertex-disjoint,
then removing one arbitrary edge from each cycle to obtain a tree $T$
satisfies $\mathcal E(H)\ge\mathcal E(T)$. Their Theorem~4 establishes the
claim when no cycle has length divisible by four; this corrects and
extends an earlier odd-cycle result of Ashraf~\cite{ashraf}.
Ding, Li and Yan~\cite[Theorem~2 and Remark~2]{dly} later proved
an energy increase on adding a tree edge that closes a cycle of length
$0\bmod4$ when a pendant vertex is directly adjacent to a cycle vertex
different from both ends of the added edge. The counterexample below
has no pendant vertex directly adjacent to the cycle, so it lies outside
that theorem's hypotheses. Other sufficient conditions, such as the
common-external-neighborhood result of Tang, Lin and Li~\cite{tll}
and its strengthening by Shi, Wang and So~\cite{sws}, are different from
the conjecture considered here.

\begin{theorem}
There exists a connected simple graph $G$ on 50 vertices with exactly
one cycle, of length eight, and an edge $e$ of that cycle such that
$T=G-e$ is a tree and
\[
 \mathcal E(G)-\mathcal E(T)\le -\frac1{1250}<0.
\]
In particular, Conjecture~5 of~\cite{akbari} is false.
\end{theorem}

Take a cycle with successive vertices $0,1,\ldots,7$. At each of
vertices $u=0,7$, attach seven disjoint two-leaf stars. Write
$c_{u,j}$ for a star center and $l_{u,j,1},l_{u,j,2}$ for its leaves
($j=0,\ldots,6$). The new edges are $u c_{u,j}$ and
$c_{u,j}l_{u,j,k}$ for $k=1,2$; all these vertices are distinct.
There are $8+2\cdot7\cdot3=50$ vertices and 50 edges.
Every attachment edge is a bridge, so the sole cycle is the original
$C_8$. In particular the graph is $C_4$-free even in the noninduced sense.
Let $e=\{0,7\}$. Deleting $e$ leaves a connected acyclic graph,
as required. Thus it remains only to prove the strict energy inequality.

\section{An exact integer block reduction}
Put $A_0=A_T$ and $A_1=A_G$. We describe an integer basis that works
for both matrices. Write $e_x$ for the standard coordinate vector at
vertex $x$, and abbreviate
\[
 C_{u,j}=e_{c_{u,j}},\qquad
 L_{u,j}=e_{l_{u,j,1}}+e_{l_{u,j,2}}.
\]
For each end $u$ and star $j$, the vector
$e_{l_{u,j,1}}-e_{l_{u,j,2}}$ is killed by both adjacency matrices.
These are 14 first basis vectors.

For each end and $0\le j<6$, take the ordered pair
\[
 (C_{u,j}-C_{u,6},\ L_{u,j}-L_{u,6}).
\]
Both matrices act on this pair by the same $2\times2$ block
\[
 P=\begin{pmatrix}0&2\\1&0\end{pmatrix}.
\]
This gives 12 such blocks. Let $\bar C_u=\sum_{j=0}^6 C_{u,j}$ and
$\bar L_u=\sum_{j=0}^6 L_{u,j}$. The remaining twelve basis vectors
are the following ordered six-tuples, first with sign $s=+1$, then
with sign $s=-1$:
\[
 \bar L_0+s\bar L_7,\quad \bar C_0+s\bar C_7,\quad
 e_0+s e_7,\quad e_1+s e_6,\quad e_2+s e_5,\quad e_3+s e_4.
\]
They form a basis together with the preceding 38 vectors. Indeed,
the leaf-difference coordinate is half the difference of
the two leaf coordinates. For each end, if the original coordinates
are $c_j,l_{j,1},l_{j,2}$, put
\[
 c_*=\frac17\sum_j c_j,\qquad
 l_*=\frac{1}{14}\sum_j(l_{j,1}+l_{j,2}).
\]
Then the difference-basis coefficients are $c_j-c_*$ and
$(l_{j,1}+l_{j,2})/2-l_*$ for $j<6$, and the reflected aggregate
coefficients are the half sum or half difference of the two ends'
$c_*$ or $l_*$. Old-vertex reflected coefficients are similarly half
sums or half differences. These formulas give an explicit inverse,
whose entries have denominator dividing 28.

In this basis, the adjacency matrix $A_h$ is block diagonal, with
14 zero coordinates, twelve copies of $P$, and the two matrices
$Q_{h,s}$ ($s=+1,-1$):
\[
 Q_{h,s}=\begin{pmatrix}
 0&1&0&0&0&0\\
 2&0&1&0&0&0\\
 0&7&sh&1&0&0\\
 0&0&1&0&1&0\\
 0&0&0&1&0&1\\
 0&0&0&0&1&s
 \end{pmatrix}.
\]
For example, adjacency maps $\bar L_u$ to $2\bar C_u$,
$\bar C_u$ to $\bar L_u+7e_u$, and $e_u$ to $\bar C_u$ plus
its old neighbors. The edge $3\! -\!4$ within a reflected pair
contributes the last diagonal entry $s$, and the optional edge
$0\! -\!7$ contributes $sh$ on the third diagonal entry.
These observations verify each block directly. Conjugating
$-Q_{h,+1}$ by the diagonal matrix with entries $1,-1,1,-1,1,-1$
gives $Q_{h,-1}$.

Let $p_h(x)=\det(xI-Q_{h,+1})$. The tridiagonal determinant
recurrence $D_0=1$, $D_1=x$, and
\[
 D_{i+1}=(x-d_{i+1})D_i-w_iD_{i-1}
\]
uses the diagonal $d=(0,0,h,0,0,1)$ and the products of consecutive
upper/lower off-diagonal entries $w=(2,7,1,1,1)$. It gives
\begin{align*}
 p_0(x)&=x^6-x^5-12x^4+11x^3+21x^2-11x-2,\\
 p_1(x)&=x^6-2x^5-11x^4+15x^3+18x^2-15x.
\end{align*}
Consequently the exact characteristic polynomial of $A_h$ is
\[
 x^{14}(x^2-2)^{12}p_h(x)p_h(-x).
\]
This includes all 50 eigenvalues with multiplicity. The factor
$x^{14}(x^2-2)^{12}$ is common to both graphs and contributes the
same energy. If $s_h$ is the sum of absolute values of the six roots
of $p_h$, then
\[
 \mathcal E(G)-\mathcal E(T)=2(s_1-s_0).
\]

\section{Exact rational root comparison}
The following table gives six mutually disjoint intervals for each
sextic. All endpoints are divided by $100000$; the exact zero root of
$p_1$ is given as a singleton. For every other interval, the signs of
the polynomial at its endpoints are opposite.
\[
\begin{array}{r r|c@{\qquad}r r|c}
\multicolumn{3}{c}{p_0}&\multicolumn{3}{c}{p_1}\\
\text{lower}&\text{upper}&\text{signs}&\text{lower}&\text{upper}&\text{signs}\\\hline
-314579&-314578&+,-&-279129&-279128&+,-\\
-126240&-126239&-,+&-126181&-126180&-,+\\
-14514&-14513&+,-&0&0&0\\
61588&61589&-,+&66012&66013&-,+\\
179015&179016&+,-&179128&179129&+,-\\
314727&314728&-,+&360167&360168&-,+
\end{array}
\]
To verify the signs with integer arithmetic, write
$p_h(x)=\sum_{i=0}^6 a_i x^i$ and use
\[
 100000^6p_h\left(\frac z{100000}\right)=
 \sum_{i=0}^6 a_i z^i100000^{6-i}.
\]
The intermediate value theorem supplies one root in each interval.
The intervals are disjoint, and the polynomials have degree six,
so these are precisely their six roots, each simple. Thus adding the
smaller absolute endpoints for $p_0$, and the larger absolute
endpoints for $p_1$, yields
\[
 s_0\ge \frac{1010660}{100000},\qquad
 s_1\le \frac{1010620}{100000}.
\]
It follows that
\[
 \mathcal E(G)-\mathcal E(T)\le
 2\left(\frac{1010620-1010660}{100000}\right)
 =-\frac1{1250}<0.
\]
This proves the theorem without approximate eigenvalue computations.
No claim is made that the counterexample has minimum possible order.

\section*{Proof verification}
The accompanying Lean 4.19.0 project proves the literal universal negation

\noindent\texttt{Akbari.original\_counterexample}.

The exact pinned Mathlib revision is
listed in the accompanying reproduction project.
It verifies the actual cycle-edge deletion, the integer matrix identities
$BE=28I$ and $A_hB=BJ_h$ by sparse sums, the block determinant via
two sparse Laplace expansions, and the root intervals by exact polynomial
evaluation and the intermediate value theorem. The characteristic-root
multiset of each witness has cardinality 50; the exact energy bound is
\texttt{Akbari.energy\_gap}. A clean source-only build and a separate
trust-zero audit of 157 named declarations succeeded. Every printed axiom
is one of Lean's standard \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}; no unproved hypotheses or external computation
are required. The optional Python diagnostics independently reproduce the
integer certificates but are not proof dependencies.

\section*{AI-use disclosure}
This research was directed by Daniel Cahill. AI assistance was used
in developing and checking the proof, preparing the manuscript and
implementing the accompanying formalization.

\end{document}